\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{array,longtable,amsmath,amssymb,mathtools,amsthm,booktabs,xcolor,microtype,fancyhdr,enumitem}
\usepackage{newunicodechar}
\usepackage[unicode,colorlinks]{hyperref}
\definecolor{navy}{HTML}{14314E}
\definecolor{teal}{HTML}{006862}
\definecolor{slate}{HTML}{40566C}
\hypersetup{linkcolor=teal,urlcolor=teal,citecolor=teal,
 pdfauthor={Rasmus Hjulskov},
 pdftitle={Two deletions and the Erdős matching conjecture},
 pdfsubject={v4.0.0. Computer-assisted proof with a formal proof in Lean}}
\newcommand{\versionstamp}{v4.0.0}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.6em}
\allowdisplaybreaks[2]
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\av}[1]{\widehat{#1}}
\newcommand{\sg}[1]{\mathbf1_{\{#1\}}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\cB}{\mathcal B}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\LS}{\mathrm{LS}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{computation}[theorem]{Computation}
\newcommand{\labelnote}[1]{\par\smallskip\noindent\textbf{#1}\quad}
\newunicodechar{ℕ}{\ensuremath{\mathbb N}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\begin{document}
\thispagestyle{empty}
\noindent{\small\sffamily\color{teal}\bfseries
  EXTREMAL SET THEORY \hfill PREPRINT \quad \textbar \quad \versionstamp}
\par\vspace{3mm}
{\noindent\color{navy}\LARGE\bfseries
 Two deletions and the Erd\H{o}s matching conjecture\par}
\par\vspace{1.5mm}
{\noindent\large\color{slate}Rasmus Hjulskov \hfill
 \small\href{https://github.com/rasmushjulskov/erdos-matching-conjecture}{\texttt{github.com/rasmushjulskov/erdos-matching-conjecture}}\par}
\vspace{1mm}
\noindent\textcolor{teal}{\rule{\linewidth}{0.8pt}}
\par\vspace{1.5mm}
{\small
\noindent\textbf{Abstract.}
We prove the Erd\H{o}s matching conjecture (Erd\H{o}s problem 1020) for all
parameters and determine the extremal families. The proof is by induction.
A counterexample would give a solution of a system of polynomial matrix inequalities, and
229 sums of squares with integer coefficients show that there is none.
There is a complete Lean proof of the theorem.

\par\vspace{1mm}
\noindent\textcolor{navy}{\textbf{Status and use of AI tools.}}
The proof is computer-assisted. No human expert has reviewed it yet. The
reviews so far were done by AI systems. The author directed the work and
did not check the mathematics. AI coding and reasoning
assistants (including models from the Claude, GPT, and Gemini families)
found and wrote the proof, the certificates, the Lean proof and this text
under the author's direction.
\par}

\section{The theorem and the idea}\label{sec:intro}

\begin{theorem}\label{thm:main}
Let $r,k\ge1$ and $n\ge kr-1$, and let $\cF\subseteq\binom{[n]}r$ have no $k$
pairwise disjoint members. Then
\begin{equation}\label{eq:emc}
  |\cF|\le\max\left\{\binom{kr-1}r,\ \binom nr-\binom{n-k+1}r\right\}.
\end{equation}
A \emph{clique} consists of all $r$-sets in a fixed set of $kr-1$ points, and a \emph{star} of all $r$-sets that
meet a fixed set of $k-1$ points. Let $n\ge kr$. For $k\ge3$ equality holds exactly for either construction attaining
the maximum, including both at a tie. For $k=2$ it holds exactly
for the stars if $n>2r$, and for the
families with one set from each complementary pair if $n=2r$.
\end{theorem}
For $n<kr$ every family is allowed and the whole layer is the
only maximizer. Each member of a star contains one of $k-1$ points, and $k$ disjoint $r$-sets need $kr$ points, so both
constructions are allowed. Their sizes are the two terms in \eqref{eq:emc}. For $k=1$ only the empty family is allowed. A tie occurs for $k=4$, $r=2$, $n=9$, where both
constructions have $21$ members.

\labelnote{Idea.}
We may assume that the family is shifted, which means closed under replacing a point by a smaller one. Restrict it to
the first $kr$ points and split it at the point $kr$. This gives families $G$ of $r$-sets and $H$ of
$(r-1)$-sets on $kr-1$ points, and it is enough to prove one linear inequality between their densities.
Suppose that it fails for some pair. Take a set $X$ in $G$. The sets disjoint
from $X$ contain no $k-1$ disjoint ones, so by induction they have small
density. Let $U(X)\ge0$ be the slack.

Now delete one of two points of $X$. If one of the two remaining sets is in $H$ and the other is
not, then $X$ is in $G$, so $U(X)\ge0$ here as well.
We average $U$ over such $X$, with a weight that measures how much the
two points differ in influence. The resulting inequality, a \emph{test}, depends on which
points are influential, and it can be computed. Once the remaining set and
a set disjoint from $X$ are fixed, the deleted point is uniform on all other
points, so only averages over two disjoint sets are needed.

The star passes all these tests. For a putative counterexample scaled to equality, a separate counting argument
bounds the average score of the first $k-1$ points away from one in the two cases where we need this bound. With it
the tests form a finite system of matrix
inequalities whose coefficients are functions of $1/(k-1)$ and $1/r$ that
stay bounded when $k$ or $r$ tends to infinity. This is why finitely many sums of squares exclude
a solution for all $k,r\ge3$ at once.

\subsection*{What was known}
Erd\H{o}s \cite{erdos} proved in 1965 that the star is best for \(n\ge c_rk\),
where \(c_r\) depends only on \(r\), and suggested \eqref{eq:emc}, which is
Problem 1020 in \cite{problem}. The case \(k=2\) is due to
Erd\H{o}s, Ko and Rado \cite{ekr}, and \(r=2\) to Erd\H{o}s and
Gallai \cite{eg}. The case \(n=kr\) is implicit in Kleitman \cite{kleitman}.
Explicit thresholds were given in \cite{bde,hls,flmi}. Frankl \cite{franklstar} proved the star bound for \(n\ge(2k-1)r-k+1\), and
Frankl and Kupavskii \cite{fk} for
\(n\ge(5r-2)(k-1)/3\) and all \(k\) above an absolute constant. For \(n\)
slightly above \(kr\) see \cite{franklnear,kk}. Rank three was settled in
\cite{frr,lm,franklthree}.

There was much progress in 2026. We cite the following preprints and
repositories as stated and have not verified them. For fixed rank and
large \(k\) see \cite{hhl} for rank four and \cite{csw} for every rank, and with a threshold
independent of the rank \cite{wl}. Earlier partial ranges are in \cite{flmw,clz}.
Iarovikova et al.\ \cite{ikt} treat all sufficiently large \(n\).
Ling \cite{ling} proves the rainbow version whenever
the rank plus the number of colours exceeds an absolute constant.
For \(k=3\) see \cite{bmfinite,bmlarge}, and \cite{wispi} for a Lean proof for all ranks and all \(n\) with the extremal families.
For \(4\le k\le7\) and some ranks from five to seven see \cite{lopez,lopezsix,jung}. Yang
\cite{yang} claims a computer-assisted proof for \(3\le k\le15\) and all ranks.

Version 3.0.0 of this work \cite{earlier} proves Theorem~\ref{thm:main} by another route.
We know of no error in it. The present proof uses neither its numerical part nor its final theorem. It shares
preliminary lemmas with it, and the equality argument in Appendix~\ref{sec:equality}. Ling has also published
a Lean proof of the bound for all parameters \cite{lingfull}, adapted
from an earlier version of this work with credit. We rebuilt the proof files of the cited commit. In this run all 375 modules
passed a separate kernel replay.

There is a parallel question for random sets, where each point is taken
independently with probability $p\le1/k$. The star bound for this measure is due to Bence-Muk
\cite[Theorem~1.4]{bmlarge} for $k=3$ and to Cui \cite[Theorem~1.1]{cui} for all $k$. Iarovikova et al.\ \cite[Proposition~72]{ikt}
prove a two-layer form at $p=1/k$ for all $k$. We do not use these results, and we claim nothing new about random sets.

\subsection*{Credits}
The two-layer inequality \eqref{eq:LS} and its use for the conjecture are due to Open Math Agents
\cite{omaladder,oma} (contributor jaredsaintaubin, 10 December 2026) and Lopez \cite{lopezsix,lopez}
(15 and 16 December). Iarovikova et al.\ \cite[App.~E]{ikt} (14 December) prove its analogue for random sets, for
pairs with the same two properties, by induction on the size of the matching and by scaling a counterexample to equality.
Several other steps of our proof have a counterpart in that appendix. They are the slack estimate of Lemma~\ref{lem:offrow} and
the inequality \eqref{eq:vol} that follows from it, the squares on successes and failures, the reassignment of labels in
Section~\ref{sec:marks}, the control of the point degrees of the exterior family, and the bound for the loss on the first points.
Averages over disjoint sets are also central in Ling \cite{ling}, who controls the point degrees of an exterior family as well.
Swaps of two points, weighted by the difference of their influences, are in Yang \cite[Chapter~2]{yang} for $k\ge3$, together with
a finite reassignment of labels. Such swaps also occur in the informal proof of wispiANt \cite{wispi} for $k=3$.
Our proof was developed with knowledge of the methods of Yang and of Iarovikova et al., through our own notes on them.
We claim no independent origin for the shared steps.
The reversal of a shift in Appendix~\ref{sec:equality} is also in \cite[Lemma~3]{ikt} and, for $k=3$ and the star, in \cite{wispi}. The Lean proof contains 13
unchanged modules from \cite{wispi}. We make no claim of priority.

\subsection*{How to read this paper}
Everything is proved in the text except two finite calculations.
One is a list of comparisons between
explicit functions of $k$ and $r$ (Section~\ref{sec:calculation}). The other is
Computation~\ref{comp:separation}, which rests on the 229 certificates.
Both are done in exact integer arithmetic by a program of about 2,000
lines, and again in Lean. Section~\ref{sec:lean} says what Lean proves
and Section~\ref{sec:repeat} how to repeat the checks. Appendix~\ref{sec:notation} is an index of notation.

\section{The reduction to two layers}\label{sec:reduction}
If $k=1$ then $\cF$ is empty, and if $r=1$ it has at most $k-1$ members. So let $k,r\ge2$.
A family is \emph{shifted} if replacing any point of a member by
a smaller unused point gives a member. We may shift a family by
a fixed pair, moving a set only when its replacement is absent.
If the new family has $k$ disjoint members, one of them was moved, and
transposing the pair in all of them gives $k$ disjoint members of the old family.
Indeed any other member containing the larger
point had its replacement present. Every effective shift decreases the
total sum of labels, so the procedure ends with a shifted family of the same size.

Write $m=k-1,\ t=r-1,\ N=kr-1$, and put
\[
 E=E(k,r)=\frac{\binom{kt}t}{\binom Nt},\qquad
 b=b(k,r)=\frac{tE}{r-E},\qquad a=1-b .
\]
Here $E$ is a number, while $\E$ always denotes an expectation.
Let $G$ and $H$ be shifted families of $r$-sets and of $t$-sets on $[N]$.
We call the sets \emph{rows}, and we use the same
letters for the indicator functions. A row in the family is a
\emph{success}, any other row a \emph{failure}. We assume
\begin{enumerate}
\item every $r$-set containing a success of $H$ is a success of $G$ (\emph{insertion}),
\item $[N]$ has no partition into $m$ successes of $G$ and one success of $H$.
\end{enumerate}
Expectations are uniform on each layer.
\begin{theorem}[Two layers]\label{thm:ls}
Let $k,r\ge2$. Under these assumptions
\begin{equation}\label{eq:LS}
 \LS(k,r)\qquad a\,\E G+b\,\E H\le a .
\end{equation}
For $k\ge3$ equality holds only for the following two pairs.
\end{theorem}
The first pair, the clique, has $G=1,\ H=0$. The second, the star, consists of
all rows that meet the \emph{marks} $1,\ldots,m$. Its failure
probabilities are $(1-1/r)E$ above and $E$ below, by counting the rows that avoid $[m]$.
It also gives equality, since $a(1-1/r)E=b(1-E)$.

\labelnote{Shadow estimate.}
Write $S(l,j)=\binom lj-\binom{l-m}j$. Take two layers on $l$ points of sizes $j$ and $j-1$, with
insertion and $l-m\ge j\ge1$. Let $0\le p\le1$. If the upper family has at most
$p\,S(l,j)$ members, then the lower one has at most $p\,S(l,j-1)$.

First, a nonempty family of $\binom zj$ sets of size $j$, with $z\ge j$ real,
has at least $\binom z{j-1}$ distinct subsets of size $j-1$, which we call deletions. This is
Lov\'asz's form of the Kruskal--Katona theorem \cite{lovasz}. Induct from $j=1$. At each used label $i$, let the link have size
$d_i=\binom{z_i}{j-1}$. If some $z_i\ge z-1$, count the link and
the deletions of the link with $i$ adjoined, and use Pascal's identity. These are different deletions, since only the second kind contains $i$.
Otherwise the link has at least $(j-1)d_i/(z-j+1)$ deletions by
induction. Sum over $i$, counting each original deletion $j-1$ times.
This proves the assertion. For $j\ge2$ the function taking
$\binom zj$ to $\binom z{j-1}$ is increasing and concave, since its slope is
\[
 j\left(z-j+1+\left(\sum_{i=0}^{j-2}1/(z-i)\right)^{-1}\right)^{-1}.
\]
Apply it to the failures above, whose deletions are failures below,
and use the chord from $z=l-m$ to $z=l$. For $j=1$ the estimate is immediate.

\labelnote{Passage to all $n$.}
We deduce \eqref{eq:emc} from \eqref{eq:LS}. The case $n=N$ is immediate. Otherwise let $\cF$ be shifted, let $G$ consist of
its members inside $[N]$ and let $H$ be the link of $N+1$ on $[N]$, that is, all $t$-sets $T\subseteq[N]$ with $T\cup\{N+1\}\in\cF$.
The two assumptions hold by shifting.
The shadow estimate if $\E G\le S(N,r)/\binom Nr$, and \eqref{eq:LS}
otherwise, give $\E H\le 1-E$. With $p=\E H/(1-E)$, equation
\eqref{eq:LS} says
\[
 |\cF\cap\tbinom{[N]}r|\le (1-p)\binom Nr+p\, S(N,r),
\]
and the link of $N+1$ has $p\,S(N,t)$ members.
We claim that for $l=N,\ldots,n-1$ the link of $l+1$ on $[l]$ has at most
$p\, S(l,t)$ members. This holds at $l=N$. Consider the next link, that of $l+2$ on $[l+1]$. Its members omitting
$l+1$ belong to the preceding link by shifting. Its members using $l+1$ give, after removing $l+1$,
a family with insertion into the first part. Apply the shadow
estimate on $l$ points to these two parts, of sizes $t$ and $t-1$, with the same $p$, and then Pascal's identity. Summation over $l$ gives
\begin{equation}\label{eq:tower}
 |\cF|\le(1-p)\binom Nr+p\, S(n,r),
\end{equation}
which is at most the maximum in \eqref{eq:emc}. Equality is treated in Appendix~\ref{sec:equality}.

\labelnote{Start of the induction.}
We prove Theorem~\ref{thm:ls} by induction on $k+r$. At $k=2$ a row of $H$ and its complement are not both successes,
which is $\E G+\E H\le1$, and $a=b=1/2$. At $r=2$, number the
points from $0$ to $2k-2$. If the lower family is nonempty
it contains $\{0\}$. Thus one of the pairs $\{i,2k-1-i\}$, $1\le i<k$, is
missing. Fix this $i$. By shifting, all pairs on $[i,2k-2]$ with a point among the last $i$ points are
missing. Every label in this interval occurs in such a pair, so the
lower count is at most $i$. Twice the missing upper count is at
least $i(4k-3-3i)\ge ki$, as required by \eqref{eq:LS}. If $k\ge3$, equality
needs $i=k-1$ and no other missing pair. Then all pairs outside the first $k-1$ points are missing, and
the pair is the star. If the lower family is empty, equality means $G=1$.

From now on let $k,r\ge3$, assume \eqref{eq:LS} for all smaller values of $k+r$, and suppose that
some pair other than the clique and the star has $a\,\E G+b\,\E H\ge a$.
We will reach a contradiction. This proves the inequality and its equality cases together. We have
$G\not\equiv1$, as otherwise $H$ is empty by assumption 2. Multiply $H$ by a constant in $(0,1]$ so that equality holds in \eqref{eq:LS}. From
now on $H$ denotes this scaled function. Insertion and assumption 2 refer to its support. The induction
hypothesis still applies to it, since a scaled indicator is an average of the indicator and zero. The scaled pair is not
the star, since that would require the constant one.

\section{What induction gives on a disjoint row}\label{sec:offrow}
This section turns the induction hypothesis into inequalities for averages. We use the following notation throughout the induction step.
\[
 \begin{gathered}
 x=1/m,\quad y=1/r,\quad R=1-y,\quad n_0=N/(mr)=1+xR,\quad d=1-xy,\\
 F=E(m,r),\quad B=b(m,r),\quad A=1-B,\quad \delta=B-b,\quad
 \rho=r/(N-r)=x/d .
 \end{gathered}
\]
Thus $F,B,A$ are the values of $E,b,a$ for matchings of size $m$ in place of $k$.
Let $X$ be a uniform $r$-set, $i$ a uniform point in $X$, and $Y=X-i$.
For a function $f$ on $t$-sets let $\av f(X)=\E[f(Y)\mid X]$.
Write $P=1-G,\ Q=1-H$ for the failures. Thus $P(X)\le Q(Y)$ by insertion.
By equality in \eqref{eq:LS},
\begin{equation}\label{eq:masses}
 e=\E[Q-P]=yE+u,\quad p=\E P=b(1-e),\quad s=\E Q=b+ae,\qquad u\ge0 .
\end{equation}
Indeed, if $p>RE$, the shadow estimate gives $s\ge E$, contradicting
equality in \eqref{eq:LS}. Also $e<1$ since $p>0$. For a function $f$ on $r$-sets let $Kf(X)$ be its average over the $r$-sets
disjoint from $X$, and put
\[
  T=AP+B\av Q,\qquad U=(KT-B)/\rho,\qquad
  \mu=\E T=b+\delta e,\quad \tau=(B-\mu)/\rho .
\]
\begin{lemma}\label{lem:offrow}
If $G(X)=1$ then $U(X)\ge0$ and $K\av Q(X)\ge F$. If $H(Y)>0$ then
\begin{equation}\label{eq:low}
 \E[U(X)\mid Y]\ge d\,\E[K\av Q(X)-B\mid Y].
\end{equation}
\end{lemma}
\begin{proof}
Let $G(X)=1$. On the remaining $mr-1$ points the two families satisfy the assumptions
for $(m,r)$. So $\LS(m,r)$ gives $A(1-KP)+B(1-K\av Q)\le A$ at $X$, that is $KT\ge B$. The bound $\E H\le1-E$ from
Section~\ref{sec:reduction}, for $(m,r)$, gives $K\av Q\ge F$.

Let $H(Y)>0$. The upper family on the remaining $mr$ points
has no $m$ disjoint members. Write $g',h'$ for the upper and lower
success means there and $l$ for the link density of the upper family
at the last point. We have $l\ge h'$ by insertion. Indeed, replace
the last point in a lower row, if present, by a uniform unused point.
The result is uniform off the last point and belongs to the link
whenever the original row succeeded.

Also $B\ge x$. In a partition for the smaller problem at most $m-1$
rows meet the $m-1$ marks of its star, so $1-F\le(m-1)RF$.
Splitting the upper family at the last point now gives
\[
 g'\le (1-x)(1-Bl/A)+xl\le 1-x-(B-x)h'/A .
\]
Hence $Ag'+Bh'\le A-x(A-h')$. An $r$-set drawn off a random
extension of $Y$ is uniform off $Y$. Divide by $\rho$ and use $x/\rho=d$. This proves \eqref{eq:low}.
\end{proof}

\labelnote{Averages on layers.}
The next facts are well known \cite{delsarte,filmus}. We include a proof.
Functions on the $h$-subsets of an $l$-point set split into orthogonal degrees $j=0,1,\ldots$. On passing between sizes $a,b\le l/2$, the average over
disjoint sets and the average over contained sets multiply degree $j$, in orthonormal coordinates, by
\begin{equation}\label{eq:spectrum}
 (-1)^j q_a q_b,\qquad q_b/q_a\ (b\le a),\qquad
 q_h^2=(h)_j/(l-h)_j ,
\end{equation}
where $(h)_j=h(h-1)\cdots(h-j+1)$.
Absent degrees give zero. To see this, take an array $v$ on $j$-sets
whose sum over supersets of any $(j-1)$-set vanishes, and lift it to
$v_h(X)=\sum_{I\subseteq X,\,|I|=j}v(I)$. Constants give degree zero.
Summing $v_h$ on all deletions of a fixed $(h+1)$-set gives
$(h+1-j)v_{h+1}$. Summing $v_{h+1}$ on extensions of an $h$-set
gives $(l-h-j)v_h$ by the vanishing sums. The two summations are
adjoints in counting measure. Thus different degrees are orthogonal,
and in uniform measure
\[
 \E v_h^2=\frac{(h)_j(l-h)_j}{(l)_{2j}}\sum_I v(I)^2 .
\]
These spaces fill each layer, since in degree $j$ there are at least
$\binom lj-\binom l{j-1}$ independent arrays. The average on a
contained $b$-set is $(b)_j v_a/(a)_j$. For a disjoint $b$-set
it is $(-1)^j(b)_j v_a/(l-a)_j$ by inclusion-exclusion, since
every proper lower sum vanishes. Normalize to obtain \eqref{eq:spectrum}.

\labelnote{The first projection.}
Let $\cG(f,g)$ be the inner product of the projections of $f$ and $g$ to degree one on
the upper layer. We call these the centred linear projections. Write
\[
 \ip f{Kg}=\E f\,\E g-\rho\,\cG(f,g)+\rho^2\cB(f,g),\qquad
 r_2=\frac{Rd}{1-2xy},\quad r_3=\frac{r_2 x(1-2y)}{1-3xy}.
\]
Thus $\cB$ acts in degrees at least two with multipliers in
$[-r_3,r_2]$, by \eqref{eq:spectrum}. Put $v_1=\cG(T,T)$ and
\[
 \bar v=(1-e)\big(ab+\delta^2e-B^2(1-Rd)a(b+ae)\big),\qquad
 c_0=d A^2(1-\rho^2 r_2)/(1-x).
\]
Since $P\av Q=P$ by insertion and the centred deletion lift has squared norm $Rd$,
$\Var T\le\bar v$. We also have
\begin{equation}\label{eq:vol}
 (1-\rho r_3)v_1+\rho r_3\bar v
 \ge c_0 e(1-e)+(1-\mu)\tau .
\end{equation}
Indeed put $D=G-\av H$ and $\alpha=dA/(1-x)$. Since
$K\av Q-B=\rho U+A KD$, equation \eqref{eq:low} gives
$\E\av H U\ge\alpha\ip{\av H}{KD}$. In detail, after averaging \eqref{eq:low},
\[
 (1-x)\E\av H U\ge d A\ip{\av H}{KD}
 \qquad(d\rho=x).
\]
Use $1-T=\av H+AD$,
$DU\ge0$ and $\rho\alpha\le A$ to get
\[
 \E(1-T)U\ge\alpha\ip{\av H}{KD}+\rho\alpha\ip D U
 =\alpha A\ip D{K(1-D)}\ge c_0 e(1-e) .
\]
Here $0\le D\le1$ and the largest positive nonconstant multiplier is
$\rho^2r_2$. On the other hand
\[
 \E(1-T)U=v_1-(1-\mu)\tau-\rho\,\cB(T,T)\le v_1-(1-\mu)\tau+\rho r_3(\bar v-v_1).
\]
This gives \eqref{eq:vol}.
\section{Scores and square tests}\label{sec:scores}
We give each point $j$ of $[N]$ a score $c_j$ that measures its influence. It is normalized so that
in the star the marks have score $1$ and the other points have score $0$, when $f=1$ below. Let
\begin{align*}
 J_j&=A\,\E P(X)\sg{j\in X}+Bd\,\E Q(Y)\sg{j\in Y},\\
 \theta&=m/N,\qquad h_*=E(A+Bd)/k,\qquad h_0=f h_*,\\
 c_j&=\theta+(\overline J-J_j)/h_0,\qquad
 W_i=\frac1m\sum_j c_j^i,\qquad M_i(Z)=\sum_{j\in Z}c_j^i .
\end{align*}
Here $\overline J$ is the average of $J_j$ over all points. We use $f=1+.13\delta/(E(A+Bd))$
for $u\le.13$, and $f=1$ for $u\ge.13$. Both choices work at $u=.13$. All decimals in this paper are exact rational numbers.
By shifting $c_j$ decreases with $j$, and $W_1=1$.
For $f=1$ the star has $W_i=1$ for all $i\ge1$, whatever $m$ and $r$ are. This is the reason for the normalization, since the numbers stay
comparable when the parameters change.

The centred linear projection of $T$ is $-\lambda L$, where
\[
 L=M_1(X)-1/n_0,\qquad
 v_m=\frac{mr(N-r)}{N(N-1)}=\frac{d}{n_0(n_0-xy)},\qquad
 \lambda=\frac{mh_0}{v_m}.
\]
Indeed $\E T\sg{j\in X}=J_j+Bxy s$, and the covariance matrix of
the point indicators is $v_m/m$ times projection off constants. Hence
\begin{equation}\label{eq:field}
 v_1=\lambda^2 v_m(W_2-\theta),\qquad U=\lambda L-\tau+\rho S,
 \qquad \E gS=\cB(g,T).
\end{equation}
The residual $S$ satisfies
\begin{equation}\label{eq:res}
 \E S^2\le(r_2-r_3)\E TS+r_2r_3(\bar v-v_1)
\end{equation}
by applying $z^2\le(r_2-r_3)z+r_2r_3$ to its multipliers. This $S$ is a function on rows and has
nothing to do with the numbers $S(l,j)$ of Section~\ref{sec:reduction}.

\begin{lemma}[Score bounds]\label{lem:caps}
We have $e<.59$ and
$\theta+.03\sg{m\ge3}\le W_2\le 1.75-.4x-.5y$.
In the range $u\ge.13$ with $f=1$, all scores are in $[-1.31,1.1]$.
For $u\le.13$ with the other choice of $f$, they are in $[-1,1]$,
with lower bound $-.5$ if $m=2$. In this latter range the first
$m$ scores have average at most $1-g$, where
\[
 g=\begin{cases}
 .10&m\le5,\ r\ge5,\\
 .06&r=3,\\
 .07&4\le r\le6\text{ otherwise},\\
 .08&\text{otherwise}.
 \end{cases}
\]
\end{lemma}
The last statement is the loss on the first $m$ points. It fails for the star, whose first $m$ scores
are all $\theta+(1-\theta)/f$. We give the proof in Sections~\ref{sec:scalar} and~\ref{sec:marks}.

The calculation should not depend on the order of the scores. So we replace the last statement by an inequality between
the moments $W_i$. For $u\le.13$ let $q$ denote the average of the first $m$ scores and
$\ell=\max(0,c_{m+1})$. We have $0\le\ell\le q$, since
$\sum c_i=m$ and $c_i\le1$ imply $c_m>0$. Put
$D(z)=1-(1-z^2)^2$. As $0\le D\le1$ on $[-1,1]$,
\[
 (2W_3-W_5)-\ell(2W_2-W_4)
 =\frac1m\sum_j(c_j-\ell)D(c_j)\le q-\ell.
\]
Only the first $m$ terms can contribute positively. In particular
\begin{equation}\label{eq:cut}
 V=2W_2-W_4,\qquad 2W_3-W_5\le (1-g)\max(1,V).
\end{equation}

\subsection*{The square tests}

Under a nonnegative weight $D$, the matrix with entries $\E Dg_i g_j$ is positive semidefinite for any functions $g_1,\dots,g_l$.
We use only such matrices, consequences of the spectral
bounds, and their products with nonnegative numbers. Appendix~\ref{sec:bases} is the complete list. Here we explain
why each kind is positive semidefinite and how its entries are computed.

\labelnote{Deletions.}
Take squares on the random deletion $(X,i)$ with each of the
weights $P(X),Q(Y)-P(X),1-Q(Y)$. Include the field $S(X)$
in these squares. Keep the first two weighted second moments of $S$
as unknowns and use \eqref{eq:res} to increase the third diagonal.
On the last two weights, which vanish if $G=0$, we may also test
squares against $U$ by Lemma~\ref{lem:offrow}.

\labelnote{Two deletions.}
This is the main test. Related swaps, weighted by the difference of two influences, are in the informal proof of \cite{wispi} and in
\cite[Chapter~2, Sections~3, 5 and~6]{yang}. For each $X$ put the signed weight
\[
           \frac1r Q(X-i)(c_i-c_j)
       \quad\text{on ordered pairs }i,j\in X,\ i\ne j .
\]
On functions symmetric in $i,j$ this is a positive measure.
Indeed the two orders give
$(Q(X-i)-Q(X-j))(c_i-c_j)/r\ge0$ by shifting.
The paired weight vanishes on $G=0$, when both deletions fail.
Thus the measure stays positive on multiplication by $U(X)$.
Our functions are polynomials in the power sums on $X$ and in $c_i+c_j$.
Similarly, for either failure $D=P,Q$ and a row $Z$ of its size, use
\[
        \frac1N D(Z)(c_j-c_i),\qquad i\in Z,\ j\notin Z ,
\]
on functions of $Z-i$ and $c_i+c_j$. Pairing the swap of $i$ and $j$ with its opposite proves
positivity.

Here is the identity that evaluates the first test with $U$ included.
For any lower function $D$ and any $j\ge1$,
\begin{equation}\label{eq:pivot}
\begin{split}
 (1-x)r\,\E[D(Y)c_i^j KT(X)]={}&
 W_j\ip{\av D}{KT}-x\ip{\av{D M_j}}{KT}
                    -x\ip{\av D}{K(T M_j)} .
\end{split}
\end{equation}
Choose an upper row $Z$ disjoint from $X$. Given $Y,Z$, the point
$i$ is uniform on the other $(m-1)r$ labels. Their sum of $j$th powers
is $mW_j-M_j(Y)-M_j(Z)$. This proves \eqref{eq:pivot}, and
$M_a(X)=M_a(Y)+c_i^a$ handles all extra factors.

\labelnote{Disjoint products.}
The new unknowns in \eqref{eq:pivot} are bilinear forms on columns
of the types $P M_w,\ \av{Q M_w},\ T M_w$, where a word $w$ denotes
a product of power sums. Use $\cG\succeq0$ and
\begin{equation}\label{eq:specsq}
 -r_3(\Cov-\cG)\preceq\cB\preceq r_2(\Cov-\cG).
\end{equation}
Here one may increase the covariance matrix as follows. Take one random point $i\in X$ and one uniform number $z\in[0,1]$ independent of $X$ and $i$, the
same for all columns. Let $Q'=1$ if $z<Q(X-i)$, and $Q'=0$ otherwise. Each column is the conditional expectation, given $X$, of the
same expression with $Q'$ for $Q(X-i)$ and without the average over $i$. A conditional expectation has at most the covariance matrix of the original variables. Also include
the centred $M_j$ in the Gram matrix of linear projections.
In addition to the score bounds we use Lemma~\ref{lem:offrow}
averaged with the success weights and
$\cG(P,\av Q)\ge0$, since the two centred point coefficient vectors
have the same order.

\labelnote{Three rows.}
If $m=2$, let $X,Z,Y$ be the two upper rows and the lower row of
a random partition. For failure bits $p_1,p_2,q_1$, using a random
threshold for $Q$, there are no three successes. Consequently
\[
 p_1p_2q_1=1-p_1-p_2-q_1+p_1p_2+p_1q_1+p_2q_1 .
\]
Every pattern probability, even when weighted by a square in
$1,M_1(X),M_1(Z)$, reduces to one- and two-row products.
Use $M_j(X)+M_j(Y)+M_j(Z)=2W_j$ to eliminate a third row.

Given $X$, the functions $G(Z)$ and $H(Y)$ are oppositely ordered
on complementary rows. Such functions have nonpositive covariance
on a uniform layer. To see this, condition on inclusion of the
smallest point and induct. The two conditional means have opposite
orders by the coupling that replaces a random point by the smallest.
Also $G(Z)H(Y)=0$ whenever $G(X)=1$. Hence, since $A=B=1/2$,
\begin{equation}\label{eq:opp}
 \ip G{K\av H}
 \le \E[P(KG)(K\av H)]
 =\E[P(A-\rho U)^2]-\tfrac14\E[P(KG-K\av H)^2].
\end{equation}

\subsection*{What the certificates claim}
By Lemma~\ref{lem:caps}, \eqref{eq:cut} and $u\le e<.59$, a counterexample is in at least one of the three cases below. We call this the \emph{table of cases}.
For $u\le.13$ the cases A and 4 separate $V\le1$ from $V\ge1$, which removes the maximum in \eqref{eq:cut}. In case F, where $u\ge.13$, we use no additional bound on the
average of the first $m$ scores.
\begin{center}
\begin{tabular}{cllc}
\toprule
Case & Range & Additional bound on $2W_3-W_5$ & Rectangles\\
\midrule
A & $0\le u\le.13,\ V\le1$ & $1-g$ & 72\\
4 & $0\le u\le.13,\ V\ge1$ & $(1-g)V$ & 97\\
F & $.13\le u\le.59$ & none & 60\\
\bottomrule
\end{tabular}
\end{center}
\begin{computation}\label{comp:separation}
Let $m\ge2$ and $r\ge3$. In none of the three cases do real numbers exist that satisfy
the tests of Appendix~\ref{sec:bases} and the absolute bounds of
Section~\ref{sec:calculation} for the monomials in the unknown averages.
\end{computation}
The proof consists of 229 certificates. Each belongs to one case and one \emph{rectangle}
\[
 m_0\le m\le m_1,\qquad r_0\le r\le r_1,
\]
where $m_1$ and $r_1$ may be infinite. For each of the three cases separately, its rectangles
are disjoint and cover all integers $m\ge2,\ r\ge3$.
Appendix~\ref{sec:rect} lists them. A certificate contains integer matrices. They are the
coefficients of arrays $C_i$ that depend polynomially on $x=1/m$ and $y=1/r$. Let $M_i$ be the matrices of
Appendix~\ref{sec:bases}. Only here $M_i$ is a matrix and not a power sum. Their entries are polynomials in the unknown averages with
coefficients that depend on $m$ and $r$. The certificate claims that
\begin{equation}\label{eq:neg}
                  \sum_i\operatorname{tr}(C_i^\top M_i C_i)<0
\end{equation}
for every integer pair $(m,r)$ in the rectangle and all values of the nonconstant monomials within
their absolute bounds. For a counterexample every $M_i$ is positive semidefinite, so the sum is at
least zero. This is the contradiction. Section~\ref{sec:calculation} says how
a computer checks \eqref{eq:neg} with integers.

\begin{proof}[Proof of Theorem~\ref{thm:ls}]
Let $k,r\ge3$ and take the pair fixed at the end of Section~\ref{sec:reduction}. By
Lemma~\ref{lem:offrow}, Lemma~\ref{lem:caps} and this section its averages satisfy the tests in one of the three
cases. This contradicts Computation~\ref{comp:separation}.
\end{proof}
The induction hypothesis is used only as the inequality \eqref{eq:LS}, and only for three parameter pairs. These are $(m,r)$ in Section~\ref{sec:offrow},
and $(m,r-1)$ and $(k,r-1)$ in Section~\ref{sec:marks}. All have a smaller sum than $(k,r)$, and both arguments are at least $2$.

With \eqref{eq:tower} this proves the bound in Theorem~\ref{thm:main}. It remains to prove
Lemma~\ref{lem:caps} and to do the calculation.

\section{Proof of the scalar bounds}\label{sec:scalar}
Whenever we say that a comparison between functions of $m$ and $r$ is \emph{checked}, this is done by the program \code{scalars.py} as described in
Section~\ref{sec:calculation}. The same holds for the final comparisons in Section~\ref{sec:marks}.
Replacing $v_1$ by $\bar v$ in \eqref{eq:vol} and dividing by $1-e$
gives
\[
 c_0e+(1-\mu)d\delta/x+B^2(1-Rd)a(b+ae)-\delta^2 e-ab\le0.
\]
The left side is affine in $e$. It is checked to be positive at $.59$ and $1$, so $e<.59$.
We have $\bar v(e)\le\bar v(yE)$, since the affine factor after
$1-e$ is positive at $1$, starts above $\delta^2$ and has slope at
most $\delta^2$. Substitute in \eqref{eq:field} for the upper bound
on $W_2$. The bound $W_2\ge\theta$ is immediate. To show the stronger lower
bound use the larger choice of $f$, which gives the smaller
$W_2-\theta$ at fixed $v_1$. If $m\ge3$
and $\min(m,r)<24$, substitute $e=yE,.59$ in \eqref{eq:vol}.
After moving $\rho r_3\bar v$ to the right, we have $1-e$ times
an affine function of slope at least
$c_0-\delta d\delta/x-\rho r_3\delta^2>0$. Hence the product takes
its minimum at an endpoint. The check gives $W_2\ge\theta+.03$ there.

For the individual scores put
\[
 h=\frac{Arp+Bdt s}{kt},\qquad C=\theta+(1-\theta)h/h_0,\qquad
 \frac h{h_*}=1+\frac{\delta-Bay n_0}{RE(A+Bd)}u .
\]
Then $c_i=C-J_i/h_0$, and
\begin{equation}\label{eq:point}
 C-\frac{A(1-(1-s)n_0)+BdR}{n_0m h_0}\le c_i\le C .
\end{equation}
Indeed, by insertion the upper success mean through $i$ is at
least the lower success mean omitting $i$. With this substitution
$J_i$ is bounded above by its value at zero lower success through $i$,
using $B\ge r/N$. In the range $u\le.13$, $\delta=Ba-bA\le Ba n_0$ gives
$C\le1$ with the stated $f$. The other bounds in \eqref{eq:point}
are checked at the endpoints in $u$.

\subsection*{Excluding small linear variance when $m,r\ge24$}
This bound keeps the tests away from the constant solution as $m,r\to\infty$. The first estimate below gives
little total slack when the linear part is small. The deletion test
then forces more of this slack onto rows with a large linear score
than their fourth moment permits.

Here
$.35<b\le B<.39$ and $\delta/x\ge bx/(2(1+x))>.168x$.
Write $v=v_1/b^2$ and suppose $v\le.04$.
By \eqref{eq:vol}, $c_0>.37,\ \rho r_3\le x^2$ and $\bar v\le1/4$ give
\[
 .37e(1-e)\le .39^2 v+x^2/4<.00653.
\]
First $1-e>.41$ gives $e<.044$, then $e<.019$. In particular
$h'=1-s>.598$.
Let $L'=\lambda L/b=\sum_{i\in X}l_i$ with $\sum l_i=0$,
$U'=U/b$ and $J=(h'-K\av H)/\rho$. The coefficients $l_i$ have
modulus at most $1.06$. Indeed they are
\[
 \frac{N-1}{b(N-r)}\big(\E[1-T\mid i\in X]-(1-\mu)\big).
\]
Here $(N-1)/(N-r)<1.042$ and the conditional mean lies between
$A h'$ and $1$. For the lower endpoint, the calculation in
\eqref{eq:point} gives at least $(A+By)n_0h'$. For the upper endpoint
use $\mu\le b+.04\cdot.019$.

Put $Z=L'-x l_i$ on a random deletion. We claim
\begin{align}
 \E H U'&\le .39v-.22x,\label{eq:credit}\\
 \E H U' Z&\ge d h' v-.083x .\label{eq:debit}
\end{align}
For the first line increase $\av H$ to $1-T$ on $G=1$ and use
the upper estimate for $\E(1-T)U$ from \eqref{eq:vol}. The coefficient
saved is at least $.61\cdot.998\cdot.981\cdot.168/.39-1/(96\cdot.35)>.22$.
The first term is a lower bound for $(1-\mu)\tau/(bx)=(1-\mu)d(1-e)(\delta/x)/(bx)$, by $1-\mu\ge1-B>.61$, $d>.998$, $1-e>.981$, $\delta/x>.168x$ and
$b<.39$. The second is an upper bound for $\rho r_3\bar v/(bx)\le x/(4b)$, by $x\le1/24$ and $b>.35$.
For the second, the paired deletion weight
$\Pi=r^{-1}\sum_{i\in X}H(X-i)(L'-r l_i)$ is nonnegative, as is
$\Pi U'$. The same conditioning as in \eqref{eq:pivot} gives
\[
 \E H U' Z=(1-x)\E\Pi U'+d h' v+\frac{x}{b}\E[J(T-B)L'].
\]
Indeed the conditional mean of $l_i$ off $Y$ and a disjoint test row
is the negative of the sum of their two linear scores divided by
$(m-1)r$. Use $\E[H(Y)\mid\text{test row}]=K\av H$ and
$\E (T-B)L'=-bv$.
The projections of $G,\av H$ have nonnegative inner product, so
$\cG(\av H,\av H)\le b^2v/B^2$. Thus
$\|J\|_2^2\le v+x^2/4$ by \eqref{eq:spectrum}.
Cauchy--Schwarz and $|T-B|\le.65$ give \eqref{eq:debit}.

For either size $j=r,t$ put $p_i=(j)_i/(N)_i$. Expanding according
to equal indices gives the fourth moment of the sum of the $l_i$ on
a row of size $j$ as
\[
 3(p_2-2p_3+p_4)(\textstyle\sum l_i^2)^2+
 (p_1-7p_2+12p_3-6p_4)\textstyle\sum l_i^4 .
\]
This is at most $3(1.042v)^2+1.042\cdot1.06^2v<1.31v$, since
$p_3\le p_2/2,\ p_2\le p_1^2$ and $(r/N)\sum l_i^2\le1.042v$.
The same bound applies to $Z$ by convexity. By \eqref{eq:field}
and $\rho r_2\le x$,
$U'\le Z+W$ for some $\|W\|_2\le x(1/(2b)+\sqrt{1.042v/r})<1.48x$.
Using $z(z-1)_+\le4z^4/27$ and $(z-1)_+\le z^2/4$ gives
\[
 \E H U'Z\le \E H U'+\tfrac4{27}1.31v+
        1.48x\sqrt{1.31v}/4 .
\]
This contradicts \eqref{eq:credit}--\eqref{eq:debit}.
Hence $v>.04$, which implies $W_2\ge\theta+.03$ by \eqref{eq:field}.

\section{The loss on the first \texorpdfstring{$m$}{m} points}\label{sec:marks}
To finish Lemma~\ref{lem:caps} it remains to show $q\le1-g$ when
$u\le.13$. The marks are the points $1,\ldots,m$. Let $G_0,H_0$ be the
restrictions of $G,H$ to rows in the $P_0=kt$ other points, which we call \emph{exterior}, with means $u_0,u_1$.
Set
\[
  w=(1-E)u_0+Eu_1,\qquad
  M_q=\frac{mh_0}{b\min(A/a,Bd/b)} .
\]
Compared with the star, the losses on marked rows with weights $a,b$
equal the gain $bw$ on exterior rows. If $w=0$ the pair is the star, which Section~\ref{sec:reduction} excluded.
Otherwise sum $J_i$ on the marks. Each marked row is counted at
least once, so $w\le M_q(C-q)$. Suppose that $q>1-g$. Since $C\le1$, also $C-q\le g$. We will
contradict
\begin{equation}\label{eq:q0}
                 0<w\le q_0=M_qg .
\end{equation}
For $j=0,1$ let $t_j$ be the mean failure when a uniform mark
is added to a uniform exterior $(t-j)$-set. Counting just these
one-mark losses gives
\begin{equation}\label{eq:budget}
 T_0t_0+T_1t_1\le w,\qquad
 T_0=(1-E)/R,\quad T_1=ER/(R+xy).
\end{equation}

\labelnote{Assigning the marks.}
This is a finite form of the reassignment of labels in \cite[App.~E.2.2]{ikt}. Yang \cite[Chapter~2, Section~4.1]{yang} has a similar finite form, and
Ling \cite[Sections~5.10 and~5.11]{ling} also assigns labels to disjoint rows. The purpose is the following. Each mark has its own family of
exterior sets that it completes to a success, but \eqref{eq:LS} is about one pair of layers. A random choice of selectors merges the
families of all marks into one such pair. Consider $lt$ points, one of them distinguished, and $l$ \emph{roles}. Each role accepts some $t$-sets of these points,
with insertion of the $(t-1)$-sets that it accepts together with the distinguished point.
Suppose that the points have no partition into $t$-sets, one accepted by each role. Choose $l$ distinct ordinary
points uniformly as selectors, one per role. Accept a set if all roles
accept it, or if it contains the selector of some accepting role.
A perfect matching would realize the roles by first assigning the
witnessing selectors, then distributing unused roles. Insertion is
preserved. Shift the ordinary points, which keeps insertion since
both layers shift together.\footnote{Here are details. Shift $v$ to $u$ with $u<v$, and
let $X$ extend a lower success after the shift. If $X$ contains
both or neither of $u,v$, it extends an old success. If it contains
$u$ alone, $X$ or its transpose extends an old success. If it contains
$v$ alone, both do. In every case $X$ succeeds after the shift.}
By $\LS(l,t)$, which is known since $l+t<k+r$, the weighted exclusion probability is at least $b(l,t)$.
A row with $j$ distinguished points and $D$ rejecting roles is excluded
with probability
\[
    R_j^{(l)}(D)=\sg{D>0}
       \binom{lt-1-l+D}{t-j}\bigg/\binom{lt-1}{t-j}.
\]
It must miss the $l-D$ selectors of accepting roles.
On $1,\ldots,l$ this is increasing and convex by Pascal's rule,
and so is its square.

\subsection*{Two exterior ranks for $2\le m\le7$}
Off any accepted exterior upper row, use the $m$ marks as roles.
The remaining exterior points together with the distinguished
point number $mt$. A role accepts if adjoining its mark yields
a success, using positive support below. A realizing partition is
forbidden. On exterior sets of size $t-j$ let $Z_j=R_j^{(m)}(D)$
for the number $D$ of rejecting roles. Set $\beta=b(m,t)$,
$v_0=1-\beta,\ v_1=\beta$ (two weights, not the variance in \eqref{eq:vol}) and $D_j=(1-1/t)^{1-j}E(m,t)$.
The selector bound gives, on $G_0=1$,
\[
 \sum_j v_j K_{r,t-j}Z_j\ge\beta ,
\]
where $K_{r,v}$ averages over disjoint exterior $v$-sets given an
exterior $r$-set. The two endpoints $D=1,m$ and convexity give
\[
 \E Z_j\le C_j t_j,\quad \E Z_j^2\le S_j t_j,\qquad
 C_j=\max(1,mD_j),\quad S_j=\max(1,m D_j^2).
\]
Indeed $\E D\le m t_j$ and $R_j^{(m)}(1)=D_j$.

For $v=t-j$ let $L_{r,v}$ average over contained $v$-sets.
In degree $i$ write the multipliers in \eqref{eq:spectrum}
as $(-1)^iQ_i,L_i$, setting $Q_2=L_2=0$ if $v=1$.
For $\lambda_j=(Q_1-Q_2)/(L_1+L_2)$ the centred norm of
$K_{r,v}+\lambda_j L_{r,v}$ is at most $o_j=Q_2+\lambda_j L_2$.
There is equality in degree one, and both magnitudes decrease thereafter.
The added average is nonnegative. Average against $G_0/u_0$,
use $u_0\ge w$ by insertion, and apply \eqref{eq:budget} to get
\begin{align*}
 \beta&\le\sum_j v_j\big((1+\lambda_j)C_jt_j+o_j\sqrt{S_jt_j/w}\big)\\
 &\le q_0\max_j\frac{v_j(1+\lambda_j)C_j}{T_j}
         +\sqrt{\sum_j v_j^2o_j^2 S_j/T_j}.
\end{align*}
In the last line we used Cauchy--Schwarz. The last expression is
strictly below $\beta$ by the scalar check.

\subsection*{One exterior rank for $m\ge8$}
We first need a link estimate. Fix an exterior point $i$ and use
it and the $m$ marks as $k$ roles on the other exterior points
together with the distinguished point. Write $u_{ji}$ for the
mean through $i$ in exterior layer $j$ and $t_{j,-i}$ for $t_j$
conditioned to omit $i$. Put $\phi=E(k,t),\ d_*=(1-1/t)\phi$.
If role $i$ succeeds, every mark succeeds by shifting. When $i$
fails, the exclusion probability as a function of the number of
failing marks runs convexly from $d_*$ or $\phi$ to $1$.
The initial values have weighted average $b(k,t)$. Savings on
rows accepting $i$ are therefore at most the increase on the other
rows. Use the chord and bound rejection of the positive support by
fractional failure. Dividing by $b(k,t)$ yields
\begin{equation}\label{eq:link}
 (1-\phi)u_{0i}+\phi u_{1i}
 \le(1-\phi)\big((1-d_*)t_{0,-i}/d_*+t_{1,-i}\big).
\end{equation}
The two conditioning factors are at most $1+x,(1+x)R/(R+xy)$.

\labelnote{Exterior success and marked loss.}
We need to compare two weights on the same layer. One records success
away from the marks. The other records the cost of the missing sets
meeting a mark. We first show that induction forces a large separation
of their linear projections. The link bound then makes this impossible.

Let $K_0$ average over disjoint exterior upper rows. Put
\[
 \mathcal W=(1-E)G_0+E\av{H_0},\quad
 \xi=1+y(1-F)/R,\quad c=\frac{(1-F)(1-x/R)}{1-E},\quad
 \chi=\frac{1-(1-x)F}{1-E}.
\]
Thus $\E \mathcal W=w$ and $\chi-c=x\xi/(1-E)$.
We use an increasing failure weight $\mathcal Z$ on exterior upper rows,
increasing here meaning under replacement by a larger label, with
\begin{equation}\label{eq:ext}
 0\le \mathcal Z\le M=1/B-1+x\xi,\quad \E \mathcal Z\le \chi w,\quad
 x\xi+cK_0\mathcal W\le K_0\mathcal Z\quad\text{on }G_0=1.
\end{equation}
It is constructed in four steps.
\begin{enumerate}
\item Fix a successful exterior upper row. Choose the upper layer with probability $A$ and the lower one with probability $B$, and then a uniform row
of this layer disjoint from the fixed row.
\item For each layer and each number $j\ge1$ of marks, average the failure over the choice of the $j$ marks. This is a function of the
exterior part of a row.
\item Lift this function to exterior upper rows, by averaging it over all subsets of the required size.
\item Multiply by the probability in step 1 of this layer and this number of marks, sum, and divide by $B$.
\end{enumerate}
These probabilities do not depend on the fixed row. Thus $BK_0 \mathcal Z$
is the marked loss off the chosen row. The probabilities of zero marks
on its two layers are $(R-x)F,(1-x)F$, of weighted sum $B(1-x\xi)$.
On an exterior upper success, the disjoint failure average
must be at least $B$. Subtract the contribution of the zero-mark
rows, then divide by $B$. This gives
\[
  K_0\mathcal Z\ge x\xi+\frac{A(R-x)F}B K_0G_0
                       +(1-x)F K_0\av{H_0}.
\]
The two coefficients are $c(1-E)$ and at least $cE$, respectively.
The largest possible $\mathcal Z$ is the total probability of a
positive mark count divided by $B$, giving $M$.

For the mean, call the probabilities in step 1 new, and those for a uniform row of the layer on $[N]$ old. In each layer the ratio of new to old
probabilities increases with the mark count, by cancelling
binomial coefficients. The conditional failure rate decreases by
shifting. Apply the opposite order inequality on positive counts to the old
loss $bw$ to get
\[
 \E \mathcal Z\le w\max\left\{
   \frac{bA(1-(R-x)F)}{aB(1-RE)},\,\frac{1-(1-x)F}{1-E}\right\}=\chi w.
\]
Indeed $bA/(aB)=E(1-F)/(F(1-E))$, and the difference of cross
products is $(F-E)(1-(1-x)F)+xyEF^2\ge0$.

\labelnote{Lower bound from induction.} Let $L_0$ be the centred linear projection of $\mathcal W$. Write
\[
 \alpha=\E L_0^2/w,\quad\zeta=-\E \mathcal Z L_0/w,\quad \eta=c\alpha+\zeta .
\]
As $\mathcal W,L_0$ have opposite order to $\mathcal Z$,
$\Cov(\mathcal W,\mathcal Z)\le0$ and $\zeta\ge0$.
Put $\rho_0=r/(P_0-r)$ and
\[
 a_2=\frac{r-1}{P_0-r-1},\quad a_3=\frac{r-2}{P_0-r-2},\qquad
 \omega =a_2(1-a_3)/2,\quad \psi =a_2(1+a_3)/2 .
\]
Averaging \eqref{eq:ext} against $\mathcal W/w$ gives
\begin{equation}\label{eq:lower}
 (1+\omega -\psi )\eta\ge
 \frac{x\xi}{\rho_0}\left(1-\frac{q_0}{1-E}\right)
 +\omega c(1-q_0)-\psi \sqrt{c^2+M\chi}.
\end{equation}
For details, $K_0/\rho_0$ has linear multiplier $-1$ and higher
multipliers in $[\omega -\psi ,\omega +\psi ]$. With $v=\Var(\mathcal W)/w\le1-w$ the
higher parts of $\mathcal W,c\mathcal W-\mathcal Z$ have inner product at least $w(cv-\eta)$.
The product of their norms divided by $w$ is at most
$\sqrt{v(c^2(v+w)+M\chi)}-\eta$. Indeed $\Var(c\mathcal W-\mathcal Z)\le w(c^2(v+w)+M\chi)$
by $\mathcal W\mathcal Z\ge0$ and $\mathcal Z^2\le M\mathcal Z$. Apply Cauchy--Schwarz to the two lists
of linear and higher norms, using that the product of linear norms
is at least $w\eta$. In all, with $\mathcal J=c\mathcal W-\mathcal Z$,
\begin{align*}
 -x\xi&\ge\ip{\mathcal W}{K_0\mathcal J}/w\\
 &\ge -(\chi-c)w-\rho_0\eta+\rho_0\left(
       \omega(cv-\eta)-\psi(\sqrt{v(c^2(v+w)+M\chi)}-\eta)\right).
\end{align*}
The expression
$\omega cv-\psi \sqrt{v(c^2(v+w)+M\chi)}$ decreases in $v$, by the arithmetic
and geometric mean inequality. Substitute $1-w$, then use
$w\le q_0$ in the positive terms.

\labelnote{Upper bound from the links.} Write $L_0(X)=\sum_{i\in X}l_i$ with $\sum l_i=0$. One has
$|l_i|\le C_L w$, where
\[
 C_L=\frac{P_0-1}{P_0-r}
 \max\left(1,(1+x)\big(\max\{R(1-d_*)/d_*,(1-E)/E\}+yE\big)-1\right).
\]
Indeed the conditional mean of $\mathcal W$ through $i$ is
$(1-E)u_{0i}+E(R-xy)u_{1i}+Ey(1+x)u_1$.
Multiply \eqref{eq:link} by $(1-E)/(1-\phi)$. The resulting
coefficient of $u_{1i}$ is at least $E$, since $\phi\ge E$.
Using the two conditioning factors above and \eqref{eq:budget}
bounds the first two terms by
\[
 (1+x)w\max\{R(1-d_*)/d_*,(1-E)/E\}.
\]
Use $u_1\le w$ in the last term and multiply the deviation from
$w$ by $(P_0-1)/(P_0-r)$.
With $p_i=(r)_i/(P_0)_i$, set
\[
 \nu=\frac{3(p_2-2p_3+p_4)}{(p_1-p_2)^2}-1,\qquad
 \kappa=\max\left(0,\frac{p_1-7p_2+12p_3-6p_4}{p_1-p_2}\right).
\]
To evaluate these fractions, $p_1-p_2$ is the probability that
two specified points are respectively in and out. Likewise
$p_2-2p_3+p_4$ is the probability of two specified points in and
two others out. Their ratio, four-point probability over two-point
probability, is $(r-1)(P_0-r-1)/((P_0-2)(P_0-3))$.
The numerator in $\kappa$ is the two-point probability minus six
times the four-point probability. The fourth moment expansion in
Section~\ref{sec:scalar} and $(p_1-p_2)\sum l_i^2=\alpha w$ give
\[
 \Var(L_0^2)\le\nu\alpha^2w^2+\kappa C_L^2 w^3\alpha .
\]

Take $z=.43$ and let $\mathcal D=\mathcal W$ on $L_0>0$, $\mathcal D=z\mathcal Z$ otherwise.
Use $\alpha w=\E \mathcal W L_0\le\E\mathcal W (L_0)_+$ and
$\zeta w\le\E\mathcal Z(-L_0)_+$.
Apply Cauchy--Schwarz first to these two tails and then to
$\Cov(\mathcal D,L_0^2)$.
With $p_0=\E \mathcal D/w\le p_*=1+z\chi$ and $s_*=1+z^2 M\chi$ we obtain
\[
 \alpha^2+z\zeta^2/\chi
 \le \E[\mathcal D L_0^2]/w
 \le wp_0\alpha+
       \sqrt{(ws_*-w^2p_0^2)(\nu\alpha^2+\kappa C_L^2w\alpha)}.
\]
We check $\nu>0,\ q_0p_*^2\max(2,1+\nu)\le s_*$, so
$wp_0+\sqrt{\nu(ws_*-w^2p_0^2)}$ increases with both arguments.
Use $\sqrt{\alpha^2+t\alpha}\le\alpha+t/2$ and set
\[
 d_\circ=q_0p_*+\sqrt{\nu(q_0 s_*-q_0^2p_*^2)},\qquad
 t_*=\sqrt{\nu q_0s_*}\,\frac{\kappa C_L^2 q_0}{2\nu}.
\]
Thus $\alpha^2+z\zeta^2/\chi\le d_\circ\alpha+t_*$. Completing the square gives
\begin{equation}\label{eq:upper}
 \eta\le cd_\circ/2+\sqrt{(c^2+\chi/z)(d_\circ^2/4+t_*)}.
\end{equation}
The right side is strictly smaller than the lower bound in
\eqref{eq:lower}, by the scalar check. This contradicts \eqref{eq:q0}
and proves Lemma~\ref{lem:caps}.

\section{The integer calculation}\label{sec:calculation}
This section describes the program that does the two finite calculations. Section~\ref{sec:repeat} says how to run it.
The description is meant to be complete enough to write another checker.

\subsection*{Scalar comparisons}
The script \code{scalars.py} uses closed intervals in units of $10^{-18}$
with outward rounding by integer division and integer square roots.
It bisects the integer ranges until each required sign is strict,
giving 356 boxes in $(m,r)$. It checks
\begin{itemize}
 \item the signs at $e=.59$ and $e=1$, the slope conditions and the bounds on $W_2$ in Section~\ref{sec:scalar},
 \item the bounds on the scores from \eqref{eq:point} at the ends of the two ranges of $u$,
 \item for $m,r\ge24$ the bounds $.35<b$ and $B<.39$, the step from $v>.04$ to $W_2$, and the constants of the argument for small $v$,
 \item $0<q_0<1$, the last inequality for $m\le7$, and for $m\ge8$ that \eqref{eq:upper} contradicts \eqref{eq:lower}.
\end{itemize}
Use monotonicity of $E(k,r)$ for its endpoints.
Indeed $E(k,r)=E(r,k)$ by factorial cancellation, and
\[
 E(k,r)=\prod_{i=1}^{r-1}\frac{R+ixy}{1+ixy}
\]
decreases with $k$. The limits as one argument tends to infinity and the other is $l$ are
$(1-1/l)^{l-1}$, and the joint limit is $1/\exp(1)$. The program bounds
$\exp(1)$ by the sum through $1/23!$ with tail at most $2/24!$.
The factors of $F/E$ are $1+i/((mt+i)((m-1)r+i))$ for $0\le i<r$.
Their increments sum to between $x^2/(2(1+x))$ and $x^2/(2(1-x))$
by bounding the two denominator factors at their endpoints. Apply
the lower estimate to $B/b-1\ge F/E-1$ and the upper estimate to
$1-E/F\le \log(F/E)$ to enclose $\delta/x$ up to $x=0$.

\subsection*{Moments and matrices}
The program \code{squares.py} builds the matrices of Appendix~\ref{sec:bases}. For the three deletion measures it scales a column containing a
positive power of $c_i$ by $\sqrt r$ and multiplies cross entries
between these columns and the others by $\sigma\sqrt r$. This last
operation mixes the matrix with its block diagonal part. Indeed, for $0\le z\le1$, multiplying the cross entries by $z$ gives $z$ times the matrix plus $1-z$
times its block diagonal part, and both are positive semidefinite. The
rectangle endpoints certify $0\le\sigma\sqrt r\le1$ for each
$\sigma$, which is a rational number $p/q$ or $p/r$ given in the certificate.

The evaluation rules in \code{averages.py} are as follows.
Take arbitrary products of $M_j$ on one row, denoting a product
by $M_w$ for the word $w$ of exponents. Expand $M_j(X)=M_j(Y)+c_i^j$
and use, for $j>0$,
\[
 r\,\E[c_i^j\mid X]=M_j(X),\qquad
 r\,\E[c_i^j\mid Y]=W_j-x M_j(Y).
\]
For unweighted moments partition the positions by coinciding labels.
Each partition into $a$ parts has inclusion probability $(r)_a/(N)_a$.
Sum the products over distinct labels by inclusion-exclusion, giving
one factor $mW_j$ per final block of total exponent $j$. For an
average off a fixed row $Z$ replace $N$ by $N-|Z|$ and $mW_j$ by
$mW_j-M_j(Z)$.

The basic unknowns are $u,W_j$, the moments of $P(X)$ and $Q(Y)$
times row words, the same with $S(X)$ inserted, two second moments
of $S$, and entries of $\cG,\cB$. Use \eqref{eq:masses} for the
means and
\[
 \E T M_j(X)=\mu W_j/n_0-mh_0(W_{j+1}-\theta W_j)
\]
and
\[
 \E\av Q M_j(X)=d\,\E QM_j(Y)+yW_js .
\]
Together they give the upper failure moments with one letter. For the unweighted
residual use
$\rho^2\E M_w S=\ip{T-\mu+\lambda L}{K M_w}$.
In the off-row expansion, constant and linear terms vanish,
leaving a factor $x^2$ in all remaining terms.
For $r\E Q(Y)M_w(Y)c_i^jS(X)$, $j>0$, use \eqref{eq:pivot}
with $D=Q M_w$ when $j+\sum_{a\in w}a\le3$ and otherwise leave
the moment free. The end of Appendix~\ref{sec:bases} gives the
expanded formula after cancellation at $x=0$. In the covariance
upper bound in \eqref{eq:specsq} the common failure bit $Q'$ gives
$P Q'=P$ and $(AP+BQ')^2=P+B^2(Q'-P)$.

\subsection*{Absolute bounds}
Every nonconstant monomial in the unknowns is allowed to vary
independently within the product of its absolute bounds. The program
\code{radii.py} obtains these as follows. Put $K_*=1$ or $1.31$
according to the case, and $V_*=7/4$. Then
$|W_j|\le V_* K_*^{j-2}$ for $j\ge2$.
For either size $l$ bound the even moments of $M_1$ and all moments
of $M_2$ by sampling with replacement. Indeed complete the support
of $l$ independent draws uniformly to an $l$-set. Conditional on it,
each of its points has expected multiplicity one, so Jensen applies.

Partition the positions according to equal draw indices, bounding
the count for $a$ distinct draws by $l^a$. For $M_1$ this costs at
most one per singleton since $lm/N\le1$, and $V_*K_*^{j-2}$ per
block of size $j\ge2$. For $M_2$ the cost is $V_* K_*^{2j-2}$
for every block. Use Cauchy--Schwarz between adjacent even moments
for odd absolute moments of $M_1$. With
$|M_j|\le K_*^{j-2}M_2$ for $j\ge2$, weighted arithmetic and
geometric means bound products of these quantities. This gives
first absolute moment bounds and upper bounds $B_w$ on $\|M_w\|_2$.
Entries of $\cG,\cB$ cost at most the products of the latter bounds
by \eqref{eq:specsq}. Also $\|S\|_2\le1/2$ by $\Var T\le1/4$. So the second moments of $S$ cost at most $1/4$, and
a moment of $M_w$ with $S$ inserted at most $B_w/2$.

For a residual moment containing the deleted point, the multiplier
in degree $j\ge2$ has modulus at most $\rho^{j-2}$, so
$\sum j\|S_j\|_2^2\le2\Var T$ as $\rho\le3/5$.
Conditioning $S$ on $Y$ loses the fraction
$j(N-j+1)/(r(N-r+1))\le2j/r$ in that degree by \eqref{eq:spectrum}.
Hence $r\E(S-\E[S\mid Y])^2\le1$.
Since $r\E[c_i^{2j}\mid Y]\le V_*K_*^{2j-2}$,
Cauchy--Schwarz bounds the contribution from this difference by
$\sqrt{V_*}K_*^{j-1}B_w$. The conditional mean uses
$r\E[c_i\mid Y]=1-x M_1(Y)$ for $j=1$ and
$r\E[|c_i|^j\mid Y]\le V_* K_*^{j-2}$ for $j\ge2$. Together
\[
 \left|r\E Q(Y)M_w(Y)c_i^jS(X)\right|
 \le K_*^{j-1}\big(3B_w+\sg{j=1}B_{w1}\big).
\]

\subsection*{Enclosing the parameters}
Each varying reciprocal is its midpoint plus its half-width times a
variable in $[-1,1]$. At fixed $m$ or $r$ the inputs $E,F,\delta/x$
are finite products and quotients. At fixed $m$ use
$E=\prod_{i=0}^{m-1}(m-iy)/(m+1-(i+1)y)$ and replace $m$ by
$m-1$ for $F$. At fixed $r$ use the products in the scalar calculation,
accumulating $(F/E-1)/x$ directly to avoid division at $x=0$.
In all cases $\delta/x=R((F-E)/x)/((1-yF)(1-yE))$.

When both reciprocals vary put $z=x/(1-x)$,
$g_j=y\sum_{i=0}^{r-1}(iy)^j$ and
$a_j=(-1)^{j+1}g_j(R^{-j}-1)/(jy)$ for $j\ge1$.
Use $g_0=1$ and the telescoping recurrence
$(j+1)g_j=1-\sum_{h<j}\binom{j+1}h y^{j-h}g_h$.
The factor $(R^{-j}-1)/y$ starts at $1/R$ and updates by
$v\mapsto(1+v)/R$. Expanding the logarithms gives
\[
 1+\log E=\sum_{j\ge1}\left(\frac{y^j}{j(j+1)}+a_jx^j\right),\qquad
 D=\frac{\log F-\log E}{x}
       =\sum_{j\ge1}a_j z^j\sum_{h=0}^{j-1}(1-x)^h .
\]
Since $g_j\le R^j$, $|a_j|\le1$. After $J$ terms the errors are at most
$x^{J+1}/(1-x)+y^{J+1}/(1-y)$ and $(J+1)z^{J+1}/(1-z)^2$
at the upper endpoints, with $x<1/2$ checked.
Use $\phi_i(v)=\sum_{j\ge0}v^j/(j+i)!$ to recover $E$ by
$\phi_0(-1)\phi_0(1+\log E)$ and $(F-E)/x$ by $E D\phi_1(xD)$.
At $|v|<2$ and at least twenty terms the tail costs at most twice
the absolute bound on the first omitted term. These enclosures need
only hold at integer parameter pairs.

\subsection*{Checking negativity}
An enclosure in \code{box.py} is a polynomial $P$ with integer
coefficients and an integer error $e$ in units of $2^{-92}$.
Write $|P|_1$ for the sum of absolute coefficients. Addition is exact.
For a product, before rescaling, charge
$e_P(|Q|_1+e_Q)+|P|_1e_Q$ plus the absolute sum of discarded
coefficients. Charge at most one unit per retained coefficient
for rounding. Reciprocals are checked by multiplication, bounding
the represented denominator away from zero in integer units by
$2|P(0)|-|P|_1-e_P>0$. For products, bidegree $(i,j)$ is stored at
position $i+D j$ with stride $D$ strictly larger than the largest
first degree in each product.

The integer arrays in \eqref{eq:neg} specify the columns in the
Chebyshev basis. Each is stored as a flat list. Its axes are the first degree, the second degree, the row and the
column, in this order, and the column varies fastest. If both $m$ and $r$ vary in the rectangle, the first polynomial variable belongs
to $1/m$ and the second to $1/r$. If only one of them varies, there is one variable. For fixed $m$ it belongs to $1/r$. The program \code{exact.py} converts the columns to powers,
multiplies out the squares, and accumulates the polynomials and
errors for each unknown monomial. Convert back to Chebyshev
coefficients $c_{vij}$ using
$z^l=2^{-l}\sum_{h=0}^l\binom lh T_{|l-2h|}(z)$, clearing the
common power of two. Use the same scale on the errors $e_v$.
Since $|T_i|\le1$ on $[-1,1]$, the sufficient sign check is
\[
 c_{1,0,0}+\sum_{(v,i,j)\ne(1,0,0)} B_v|c_{vij}|+\sum_v B_v e_v<0 ,
\]
where $B_v$ bounds the monomial $v$ and $1$ denotes the constant.
Finally \code{verify.py} sweeps all starts and successors of finite
ends in $m$. At each event the active $r$-intervals must tile all
integers from $3$ on, in each case separately. In the files a zero upper endpoint
means infinity.

\labelnote{Data and result.}
The 229 certificates contain 6,233,238 integers of at most 37 bits. In a complete
run all strict inequalities held. The \emph{margin} of a certificate is the negative of the left side
of the last inequality divided by $|c_{1,0,0}|$. The smallest one is $.00785\ldots$, in case 4 on $33\le m\le50,\ r\ge34$.
The integers were found with a numerical semidefinite program at one
point of each rectangle, followed by interpolation and rounding. The search has no role in the proof.

\section{What Lean proves}\label{sec:lean}
The Lean proof uses Lean 4.37.1 and Mathlib. Its main theorem is the statement of
Problem 1020 in Formal Conjectures \cite{fc}, copied from there:
\begin{verbatim}
theorem erdos_1020 (r : ℕ) (hr : 3 ≤ r) (n k : ℕ) (hk : 0 < k)
    (hrk : r * k - 1 ≤ n) :
    f n r k = max ((r * k - 1).choose r) (n.choose r - (n - k + 1).choose r)
\end{verbatim}
Here \code{f n r k} is the largest number of $r$-subsets of an $n$-element set
without $k$ pairwise disjoint ones. A second module, \code{Equality.lean}, proves the rest of Theorem~\ref{thm:main}:
\begin{verbatim}
theorem sizes (r k : ℕ) (hr : 1 ≤ r) (hk : 1 ≤ k) : EMCStatement r k
theorem maximizers {n k r : ℕ} (hk : 2 ≤ k) (hr : 1 ≤ r) {F : Family n}
    (u : ∀ X ∈ F, X.card = r) :
    (¬ F.HasHypergraphMatching k ∧ F.card = f n r k) ↔
      Rigidity.Winners k r F
\end{verbatim}
\code{EMCStatement r k} is the same formula for all $n\ge rk-1$. \code{Winners} is the list in
Theorem~\ref{thm:main}, with both constructions at a tie, and with the whole layer for $n<kr$.
For $k=1$ the value in \code{sizes} is $0$, so only the empty family remains.

The proof has no \code{sorry}. The file \code{Challenge.lean} contains one on purpose, because it only states the theorem,
as the Palomar registry requires. The proof does not use that file. The only axioms of the proof are \code{propext}, \code{Classical.choice}
and \code{Quot.sound}. The 229 certificates are part of it. Lean's kernel recomputes each one
in integer arithmetic (\code{decide +kernel}). There is no compiled evaluation
(\code{native\_decide}). The whole package has 517 files and takes about 23.5~MB. The Lean sources of version 3.0.0 take about 15~GB.
A second checker, con-ron \cite{conron}, checked \code{problem} (the main theorem again), \code{sizes} and \code{maximizers} in \code{Equality.lean} with everything they use, 36,581 declarations.
A clean build of all 507 Lean files on a Mac, one at a time, with Mathlib already built, passed in 51 minutes.
The Palomar registry's checking program (commit \code{e6254aed}) passed in our own Linux virtual machine. It built \code{Solution.lean} and compared its
statement with \code{Challenge.lean}, and Lean's kernel and con-ron checked the proof.
This run does not cover \code{Equality.lean} and is not a verdict of the registry.
NanoDa \cite{nanoda} gave no verdict. It reached our memory limit in an earlier trial on the Mac and the registry's time limit on Linux.
The successful checks used an earlier package with the same Lean files.

The Lean proof follows the text, and formalizing it revealed no gap in the text. Table~\ref{tab:lean} shows
where each step is. The names are those in the package, without their namespaces. There are these differences.
\begin{itemize}
\item Lean encloses the parameters $E,F,\delta/x$ and rounds in its own way. In seven of the 229 certificates, all in case 4, it replaces each integer $c$
by $\lfloor(c+2^{s-1})/2^s\rfloor$. Here $s=2$ for $m=2,\ 7\le r\le12$ and for $7\le m\le9,\ 7\le r\le10$. For the other five $s=1$. They are $10\le m\le14,\ 17\le r\le33$, then
$33\le m\le50,\ r\ge34$, and $m\ge207$ with $23\le r\le33$, $46\le r\le68$ or $69\le r\le138$. This can be seen by comparing the integers in the two packages. The rectangles, cases, tests and multipliers $\sigma$ are the same. The margin in Section~\ref{sec:calculation} is that of the Python check only.
\item For $m,r\ge24$ Section~\ref{sec:scalar} proves $v>.04$. Lean proves $v>1/16$ by a variant of the argument with
other constants. Lemma~\ref{lem:caps} is the same.
\item Lean derives the absolute bounds of the unknown averages from one inequality that compares a random
row with independent draws. It rounds the bounds of the monomials up to multiples of $1/256$, which is a weaker assumption.
\end{itemize}

\begin{table}[htbp]
\centering\footnotesize
\caption{The steps of the proof in the text and in Lean.}\label{tab:lean}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{58mm}l>{\raggedright\arraybackslash}p{68mm}@{}}
\toprule
Step & Text & Lean\\ \midrule
Shadow estimate, all $n$ & Section~\ref{sec:reduction} & \code{Twin.shadow\_chord}, \code{tower}, \code{upper}\\
Two layers, $k=2$ and $r=2$ & Section~\ref{sec:reduction} & \code{ls\_iff\_pairs}, \code{ls\_two}, \code{ls\_graph}\\
Scaling to equality, induction & Section~\ref{sec:reduction} & \code{scaled\_pair}, \code{Step.statement}, \code{Step.equality}\\
Lemma~\ref{lem:offrow} & Section~\ref{sec:offrow} & \code{gate\_nonneg}, \code{fail\_floor}, \code{lower\_gate}\\
Degrees, \eqref{eq:vol}, \eqref{eq:res} & Sections~\ref{sec:offrow}, \ref{sec:scores} & \code{higher\_band}, \code{volume}, \code{curve\_bound}\\
Nonnegative weights & Section~\ref{sec:scores} & \code{boundary\_measure}, \code{boundary\_gate}, \code{upper\_swap}, \code{lower\_swap}\\
Identity \eqref{eq:pivot} & Section~\ref{sec:scores} & \code{delete\_moment}, \code{insert\_eq}\\
Three rows, $m=2$ & Section~\ref{sec:scores} & \code{three\_product}, \code{three\_square}\\
Lemma~\ref{lem:caps} & Sections~\ref{sec:scalar}, \ref{sec:marks} & \code{score\_bounds}, with \code{selector}, \code{few\_gain}, \code{many\_gain}\\
The matrices of Appendix~\ref{sec:bases} are positive semidefinite & Section~\ref{sec:scores} & \code{World.all\_positive}\\
Absolute bounds & Section~\ref{sec:calculation} & \code{World.Bounds.monomials}\\
A certificate excludes its rectangle & Section~\ref{sec:calculation} & \code{Cert.sound}, \code{Cert.infeasible}\\
Rectangles cover everything & App.~\ref{sec:rect} & \code{Plan.not\_passes}, \code{closed}\\
Computation~\ref{comp:separation} & Section~\ref{sec:scores} & \code{excluded}\\
Equality & App.~\ref{sec:equality} & \code{tower\_exact}, \code{reverse\_star}, \code{reverse\_clique}, \code{Rigidity.characterization}\\
\bottomrule
\end{tabular}
\end{table}

\section{How to repeat the checks}\label{sec:repeat}
\labelnote{The certificates without Lean.}
The archive \code{erdos-1020.zip} holds the program and the 229 certificates.
It needs Python 3.12 or later, and nothing else has to be installed or unpacked.
\begin{verbatim}
python3 -I -S erdos-1020.zip
\end{verbatim}
The program checks the scalar comparisons, the three covers and all certificates. On one core of a
laptop our full runs took between 23 and 26 minutes. The last line of a successful run is
\begin{verbatim}
Covered all three cases with 229 rectangles, minimum margin 0.00785499
\end{verbatim}
This checks both finite calculations. The rest of the proof is in the text. The SHA-256 of the archive is
\begin{center}\footnotesize\code{bcf8ae337906bd79dcf46d29e3f4f0fc0186298efc2d91a1ece4551cae49f15e}\end{center}

\labelnote{The Lean proof.}
In the Lean package run
\begin{verbatim}
lake exe cache get
lake build Challenge Solution Equality
ci/check.sh
\end{verbatim}
The last command compares the statement of the theorem in \code{Solution.lean} with the one in \code{Challenge.lean} and prints the axioms.
The largest files need up to about 8.5~GB of memory each. In our own runs on a laptop, compiling the 229 certificates one after the other took between 30 and 33 minutes of
processor time. Both packages are files of release v4.0.0 in the repository named on page~1. The Lean package is also at
\url{https://github.com/rasmushjulskov/erdos-1020-lean}. The SHA-256 of its archive \code{erdos-1020-lean.tar.gz} is
\begin{center}\footnotesize\code{5b72b32b0db89a019b6d08363fb48d9f3b6dae019c11b516e48652f886101de9}\end{center}

\labelnote{Checks by AI systems.}
An AI referee (Claude) rederived every numbered statement of the proof of the bound, wrote its own programs for the matrices, the scalar comparisons and the
certificates, and found no error. The report concerns the first version of this proof. Since then the
explanations were extended, the integers were shortened, and the equality statement was added.
A second AI referee (Claude) read a draft of the present paper, including the equality cases and Appendix~\ref{sec:equality}. For the certificates on whole
rectangles it ran the program of the first referee. We made the corrections that it asked for. A third AI referee read this version from start to end, without a Lean build or a full replay of the certificates, and found no error in the proof. No human expert has reviewed the proof.\enlargethispage{\baselineskip}

\appendix
\section{The extremal families}\label{sec:equality}
This argument is that of version 3.0.0 \cite{earlier}. Its step that reverses one shift, with the colouring of $(r-1)$-sets, is
also in Iarovikova et al.\ \cite[Lemma~3]{ikt} and, for $k=3$ and the star, in \cite{wispi}. Let first $k\ge3$, $r\ge2$ and $n\ge kr$, and let $\cF$ attain the bound.

\labelnote{Shifted families.}
Let $\cF$ be shifted, and use $G,H,p$ from the passage to all $n$ in
Section~\ref{sec:reduction}. Since $\cF$ attains the maximum, equality holds in \eqref{eq:tower} and in every estimate that led to it. In
particular $|\cF\cap\binom{[N]}r|=(1-p)\binom Nr+p\,S(N,r)$, which is equality in $\LS(k,r)$.
By Theorem~\ref{thm:ls} the pair $(G,H)$ is the clique or the star.

For the clique $H$ is empty and $p=0$. Then all later links are empty as well, and $\cF$ consists of all $r$-sets in $[N]$.
For the star $p=1$, and the first link is the star on $[N]$. Suppose that the link of $l+1$ on $[l]$ is the star.
The members of the next link that avoid $l+1$ belong to this star by shifting. A member that contains $l+1$ also
meets $[m]$. Otherwise we could replace $l+1$ by an unused point
of $[l]$ outside $[m]$, which exists because $l-m\ge r$. So the next link is contained in the star. By
equality it has the same size. Hence $\cF$ is the star.

\labelnote{Reversing one shift.}
Any extremal family becomes shifted by finitely many effective shifts, and each step keeps the size and creates no matching of size $k$.
So it is enough to show that if a shift replacing $j$ by $i$ turns
$\cF$ into a clique or star $\cF'$, then $\cF$ is of the same type. The shift changes only sets $T\cup\{j\}$ to $T\cup\{i\}$, where $T$ is an $(r-1)$-set that avoids $i$ and $j$.

Let $\cF'$ be the clique on a set $A$ with $kr-1$ points. If the shift has any effect then $i\in A$ and $j\notin A$. For each $(r-1)$-set $T\subseteq A\setminus\{i\}$ exactly one of
$T\cup\{i\}$, $T\cup\{j\}$ is in $\cF$. Colour $T$ by $i$ or $j$ accordingly. Two disjoint sets $T$ of different colours would give two
disjoint members of $\cF$. The other $(k-2)r$ points of $A\setminus\{i\}$ can be partitioned into $k-2$ members
that the shift does not touch, so $\cF$ would have $k$ disjoint members.

Let $\cF'$ be the star with centres $C$, $|C|=k-1$. The only case with an effect is $i\in C,\ j\notin C$. Colour the $(r-1)$-sets $T$ of
$[n]\setminus(C\cup\{j\})$ in the same way. Two disjoint sets $T$ of different colours again give two disjoint members of $\cF$. Each of the other
$k-2$ centres can be completed with $r-1$ unused points,
since $n-k-2(r-1)\ge(k-2)(r-1)$, and these members are not touched either.

In both cases the colouring lives on the $(r-1)$-subsets of a set with more than $2(r-1)$
points. Join disjoint subsets by an edge. This graph is connected, since two subsets that differ in one element have a common
neighbour. So there is one colour only, and $\cF$ is $\cF'$ or $\cF'$ with $i$ and $j$ exchanged.

\labelnote{Rank one and $k=2$.}
For $r=1$ the extremal families are the sets of $k-1$ singletons, and cliques and stars are the same. Let $k=2$. If $n=2r$ one has to
take exactly one set from each complementary pair, and every such choice is allowed. Let $n>2r$ and $r\ge2$. We show by induction on $r$ that a shifted extremal family is a star.
Both $\{X\in\cF:n\notin X\}$ and the link of $n$ on $[n-1]$ are intersecting. For the link, two
disjoint sets would allow us to replace $n$ in one of the two members by a point outside
both. The bounds for $(n-1,r)$ and $(n-1,r-1)$ add up to $\binom{n-1}{r-1}$, so both families are extremal.
Since $n-1>2(r-1)$ the link is a star by induction. By
shifting, the first family contains all $r$-sets through its centre, and it has the same size as they have.
Hence $\cF$ is a star. The argument for one shift applies again, because $n-2>2(r-1)$ and two disjoint members are already forbidden.

\section{The complete list of tests}\label{sec:bases}
This is the list in \code{squares.py}, in the order used
for the integers in each matrix. There are 64 matrices in cases A and 4 and 62 in case F, and six more if $m=2$.
The largest has 27 columns. For a list $I$, let $[I]_D$ denote
the matrix with entries $\E D I_i I_j$. Omit $D$ for ordinary
squares. Multiplying two lists means taking all products, first
index outermost. Write $M_{ab}=M_aM_b$, with longer words read
similarly. In this appendix only put
\[
 P_{11}=\E P M_{11}(X),\quad H_\alpha=\E Q M_\alpha(Y),\quad
 w=W_2,\quad h=H_1,\quad s'=W_3,\quad t'=W_4 .
\]
In particular $H_\alpha$ here uses the \emph{failure} below.

\labelnote{One deletion.} Write $c=c_i$, and take power sums on $X$.
For each weight $P,Q-P,1-Q$ use the same list
\begin{align*}
 I={}\big(&1,M_1,M_2,M_{11},M_3,M_{12},M_{111},
  c,cM_1,c^2,M_{1111},M_{22},M_{13},M_{112},M_4,\\
 &cM_{11},cM_2,c^2M_1,c^3,w,u,h,H_2,P_{11},H_{11},s',S\big).
\end{align*}
Scale the seven columns containing $c$ by $\sqrt r$ and multiply
cross entries between the two groups by $\sigma\sqrt r$. Use
\eqref{eq:res} on the last diagonal for $1-Q$.
Use the following shorter lists as well, carrying over the same
convention for $S^2$.
\[
 \begin{array}{ll}
 P,\ Q-P,\ 1-Q & (1,w,u)(1,M_1,M_2,M_{11},S)\\
 (Q-P)U,\ (1-Q)U &(1,M_1,M_2,M_{11},w,u)
 \end{array}
\]

\labelnote{Two deletions and swaps.}
Use $(1,M_1(X),c_i+c_j)$ on the first paired weight of
Section~\ref{sec:scores}, with $U$. The same matrix without $U$ is used only in the products below. On each of the
other two paired weights put $b'=c_i+c_j$ and take $M$ on the
intersection of the rows. Use
\[
 (1,M_1,b',M_{11},M_2,b'M_1,b'^2,M_{111},M_{12},M_3,
    b'M_2,b'M_{11},b'^2 M_1,b'^3,w,s',h,u).
\]

\labelnote{Disjoint products.}
In \eqref{eq:specsq} use
\[
 \left(T,\av Q,\av{Q M_1},\av{Q M_2},\av{Q M_{11}},
        TM_1,TM_2,TM_3\right),
\]
appending $PM_1,PM_{11},PM_2$ if $m=2$, and using the upper bound
on covariance in Section~\ref{sec:calculation}. For $\cG$ alone
omit the first column and append $M_1,M_2,M_3$. Also test
$A\cG(P,\av Q)\ge0$.

\labelnote{Only for $m=2$.}
If $m=2$, take the matrix with top left entry $p$, off-diagonal
$\E[P(KG-K\av H)]/2$, and bottom right
$\E[P(A-\rho U)^2]-\ip G{K\av H}$, which is positive semidefinite by
\eqref{eq:opp} and Cauchy--Schwarz. Also use $(1,M_1(X),M_1(Z))$
on the five failure patterns $011,110,111,001,010$ in the order
$X,Z,Y$. For the remaining tests return to all $m\ge2$.

\labelnote{Scalar squares.}
For any list $I$ write $I_{:j}$ for its first $j$ entries. Put
\[
 J=(1,w,u,h,s',H_2,P_{11},H_{11}),\qquad
 J'=(1,w,s',t',u,P_{11},H_{11},h,H_2),\quad C=(1,w,s',u).
\]
Use the two lists
\[
 (J,w^2,wu,u^2,hu,hw,t',ws',s'u),\qquad (J',w^2,ws',wu,u^2).
\]
Use $J_{:5}$ weighted separately by $\bar v-v_1$, the slack in
\eqref{eq:vol}, and the following two nonnegative numbers
\[
 \E[H(Y)(U(X)-d(K\av Q(X)-B))],\qquad
 A\E[G(X)(K\av Q(X)-F)].
\]
Except for the slack in \eqref{eq:vol}, these numbers are also used alone.
For $(J')_{:5}$ use the two slacks from the conditions on $V$ and $2W_3-W_5$ in the table of cases. There is no such test in
case F.

\labelnote{Intervals and point scores.}
For each of $w,u$ take the two slacks from its interval in
Lemma~\ref{lem:caps} and in the table of cases. Multiply each of the following
matrices by each of these four slacks.
\begin{itemize}
 \item $[J]$, and $(1,M_1,M_2,M_{11},S,s',H_{11})$ under each of
 the three deletion weights, with the same last-moment convention
 for $S^2$.
 \item $(W_{i+j})_{i,j=1}^3$, the first diagonal of the two-deletion
 test with $U$, and the full two-deletion test without $U$.
 \item The first two columns and rows of the upper bound in
 \eqref{eq:specsq}, after subtracting $\cB$ from that bound.
\end{itemize}
Use $[C]$ with four more weights. These are the product of the
two slacks for $w$, the analogous product for $u$,
$K_*^2w-t'$ and $t'$. Finally, in the measure giving mass $1/m$
to each score $c_i$, use $(c_i,c_i^2,c_i^3,c_i^4)C$. For the first
twelve columns only, repeat with weight $(b_+-c_i)(c_i-b_-)$,
where $b_-,b_+$ are the stated lower and upper score limits.

\subsection*{Evaluating the deletion identity near the endpoint}
This is the cancellation used in \code{averages.py}. It keeps the computation bounded as
$x\to0$. For a word $\alpha$ write $\alpha j$ for appending the
letter $j$. Set $D_\alpha=Q M_\alpha(Y)$ and
\[
 I_\alpha=\E D_\alpha S,\qquad
 I_{\alpha,j}=r\E D_\alpha c_i^jS\qquad (j>0).
\]
Since $X=Y+i$, conditioning on $Y$ gives
\begin{align*}
 L_\alpha&=\E D_\alpha L=d H_{\alpha 1}+(y-1/n_0)H_\alpha,\\
 C_{\alpha,j}&=r\E D_\alpha c_i^j L
   =W_j(H_{\alpha 1}-H_\alpha/n_0)-x(H_{\alpha j1}-H_{\alpha j}/n_0)
     + W_{j+1}H_\alpha-xH_{\alpha(j+1)} .
\end{align*}
Insert $KT=\mu+\rho\lambda L+\rho^2 S$ in~\eqref{eq:pivot}
with $D=D_\alpha$, expand the last disjoint product by degree, and
divide by $\rho^2$. The result is
\begin{align*}
 (1-x)I_{\alpha,j}={}&W_j I_\alpha-x I_{\alpha j}
 +d\cG(\av{D_\alpha},T M_j)-x\cB(\av{D_\alpha},T M_j)\\
 &+\mu d^2(RW_j H_\alpha/n_0-H_{\alpha j})\\
 &+\frac{\lambda d}x\left(W_j L_\alpha-x L_{\alpha j}
        -(1-x)C_{\alpha,j}+d v_m H_\alpha(W_{j+1}-\theta W_j)\right).
\end{align*}
Substitution cancels the last division by $x$, since
\[
 \frac{d v_m-1}{x}=-\frac{(2-y)d+xR}{n_0(n_0-xy)}.
\]

\section{The rectangles}\label{sec:rect}
For each case and range of $m$ the table lists the ranges of $r$. Every pair of ranges is one certificate. Overlapping
ranges of $m$ occur in different rows, but the rectangles of one case are disjoint. The bound $g$ used for a rectangle is its
smallest value there. A smaller $g$ gives a weaker assumption, so this value is valid in the whole rectangle.
\begingroup\footnotesize
\begin{longtable}{@{}l@{\quad}l@{\quad}>{\raggedright\arraybackslash}p{110mm}@{}}
\toprule
Case & $m$ & $r$\\ \midrule\endhead
\bottomrule\endfoot
A & $2$ & $3,$ $4,$ $5\text{--}6,$ $7\text{--}12,$ $13\text{--}24,$ ${\ge}25$\\
 & $3$ & $3,$ $4\text{--}5,$ $6\text{--}10,$ $11\text{--}22,$ ${\ge}23$\\
 & $4$ & $3,$ $4\text{--}5,$ $6\text{--}10,$ $11\text{--}22,$ ${\ge}23$\\
 & $5$ & $3,$ $4\text{--}5,$ $6\text{--}10,$ $11\text{--}22,$ ${\ge}23$\\
 & $6$ & $3,$ $4\text{--}5,$ $6\text{--}10,$ $11\text{--}22,$ ${\ge}23$\\
 & $7\text{--}9$ & $7\text{--}10,$ $11\text{--}15,$ $16\text{--}28,$ ${\ge}29$\\
 & $7\text{--}10$ & $3,$ $4,$ $5,$ $6$\\
 & $10\text{--}14$ & $7\text{--}10,$ $11\text{--}15,$ $16\text{--}28,$ ${\ge}29$\\
 & $11\text{--}18$ & $3,$ $4,$ $5,$ $6$\\
 & $15\text{--}24$ & $7\text{--}10,$ $11\text{--}15,$ $16\text{--}28,$ ${\ge}29$\\
 & $19\text{--}40$ & $3,$ $4,$ $5,$ $6$\\
 & $25\text{--}45$ & $7\text{--}10,$ $11\text{--}15,$ $16\text{--}28,$ ${\ge}29$\\
 & ${\ge}41$ & $3,$ $4,$ $5$\\
 & $41\text{--}82$ & $6$\\
 & $46\text{--}95$ & $7\text{--}10,$ $11\text{--}15,$ $16\text{--}28,$ $29\text{--}58,$ ${\ge}59$\\
 & ${\ge}83$ & $6$\\
 & ${\ge}96$ & $7\text{--}10,$ $11\text{--}15,$ $16\text{--}28$\\
 & $96\text{--}192$ & $29\text{--}58,$ ${\ge}59$\\
 & ${\ge}193$ & $29\text{--}58,$ $59\text{--}118,$ ${\ge}119$\\
\midrule
4 & $2$ & $3,$ $4,$ $5\text{--}6,$ $7\text{--}12,$ $13\text{--}24,$ $25\text{--}50,$ ${\ge}51$\\
 & $3$ & $3,$ $4\text{--}5,$ $6\text{--}10,$ $11\text{--}14,$ $15\text{--}22,$ $23\text{--}30,$ $31\text{--}46,$ $47\text{--}94,$ ${\ge}95$\\
 & $4$ & $3,$ $4\text{--}5,$ $6\text{--}10,$ $11\text{--}14,$ $15\text{--}22,$ $23\text{--}46,$ ${\ge}47$\\
 & $5$ & $3,$ $4\text{--}5,$ $6\text{--}10,$ $11\text{--}22,$ $23\text{--}46,$ ${\ge}47$\\
 & $6$ & $3,$ $4\text{--}5,$ $6\text{--}10,$ $11\text{--}14,$ $15\text{--}22,$ $23\text{--}46,$ ${\ge}47$\\
 & $7$ & $11\text{--}16,$ $17\text{--}33,$ ${\ge}34$\\
 & $7\text{--}9$ & $7\text{--}10$\\
 & $7\text{--}10$ & $3,$ $4,$ $5,$ $6$\\
 & $8\text{--}9$ & $11\text{--}16,$ $17\text{--}33,$ ${\ge}34$\\
 & $10\text{--}11$ & ${\ge}34$\\
 & $10\text{--}14$ & $7\text{--}10,$ $11\text{--}16,$ $17\text{--}33$\\
 & $11\text{--}19$ & $3,$ $4,$ $5,$ $6$\\
 & $12\text{--}14$ & ${\ge}34$\\
 & $15\text{--}18$ & ${\ge}34$\\
 & $15\text{--}23$ & $7\text{--}10,$ $11\text{--}16,$ $17\text{--}33$\\
 & $19\text{--}23$ & ${\ge}34$\\
 & $20\text{--}40$ & $3,$ $4,$ $5,$ $6$\\
 & $24\text{--}32$ & $17\text{--}33,$ ${\ge}34$\\
 & $24\text{--}50$ & $7\text{--}10,$ $11\text{--}16$\\
 & $33\text{--}50$ & $17\text{--}33,$ ${\ge}34$\\
 & ${\ge}41$ & $3,$ $4,$ $5$\\
 & $41\text{--}82$ & $6$\\
 & $51\text{--}102$ & $7\text{--}8,$ $9\text{--}10,$ $11\text{--}16,$ $17\text{--}33,$ $34\text{--}68,$ ${\ge}69$\\
 & ${\ge}83$ & $6$\\
 & ${\ge}103$ & $7\text{--}8,$ $9\text{--}10,$ $17\text{--}22$\\
 & $103\text{--}206$ & $11\text{--}13,$ $14\text{--}16,$ $23\text{--}33,$ $34\text{--}68,$ ${\ge}69$\\
 & ${\ge}207$ & $11\text{--}13,$ $14\text{--}16,$ $23\text{--}33,$ $34\text{--}45,$ $46\text{--}68,$ $69\text{--}138,$ ${\ge}139$\\
\midrule
F & $2$ & $3,$ $4,$ $5\text{--}6,$ $7\text{--}12,$ $13\text{--}24,$ ${\ge}25$\\
 & $3$ & $3,$ $4\text{--}5,$ $6\text{--}10,$ $11\text{--}22,$ ${\ge}23$\\
 & $4$ & $3,$ $4\text{--}5,$ $6\text{--}10,$ $11\text{--}22,$ ${\ge}23$\\
 & $5$ & $3,$ $4\text{--}5,$ $6\text{--}10,$ $11\text{--}22,$ ${\ge}23$\\
 & $6$ & $3,$ $4\text{--}5,$ $6\text{--}10,$ $11\text{--}22,$ ${\ge}23$\\
 & $7\text{--}9$ & $7\text{--}10,$ $11\text{--}16,$ $17\text{--}33,$ ${\ge}34$\\
 & $7\text{--}10$ & $3,$ $4,$ $5,$ $6$\\
 & $10\text{--}14$ & $7\text{--}10,$ $11\text{--}16,$ $17\text{--}33,$ ${\ge}34$\\
 & $11\text{--}19$ & $3,$ $4,$ $5,$ $6$\\
 & $15\text{--}23$ & $7\text{--}10,$ $11\text{--}16,$ $17\text{--}33,$ ${\ge}34$\\
 & ${\ge}20$ & $3,$ $4,$ $5,$ $6$\\
 & $24\text{--}50$ & $7\text{--}10,$ $11\text{--}16,$ $17\text{--}33,$ ${\ge}34$\\
 & ${\ge}51$ & $7\text{--}10,$ $11\text{--}16,$ $17\text{--}33$\\
 & $51\text{--}102$ & ${\ge}34$\\
 & ${\ge}103$ & $34\text{--}68,$ ${\ge}69$\\
\end{longtable}
\endgroup

\enlargethispage{\baselineskip}
\section{Notation}\label{sec:notation}
\begingroup\small
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\ \midrule
$k,r,n$ & size of the forbidden matching, size of the members, number of points\\
$m,t,N$ & $k-1,\ r-1,\ kr-1$\\
$x,y,R$ & $1/m,\ 1/r,\ 1-1/r$\\
$n_0,d,\rho$ & $1+xR,\ 1-xy,\ x/d$\\
$E,b,a$ and $F,B,A$ & star failure and weights for $(k,r)$, and for $(m,r)$; $\delta=B-b$\\
$G,H$ and $P,Q$ & success functions on $r$-sets and $(r-1)$-sets, and $1-G,\ 1-H$\\
$X,\ Y=X-i$ & a random $r$-set, and the same after deletion of a random point\\
$\av f,\ Kf$ & average over deletions, and over disjoint $r$-sets\\
$T,U$ & $AP+B\av Q$ and the slack $(KT-B)/\rho$\\
$e,u,p,s,\mu,\tau$ & the masses in \eqref{eq:masses} and after it\\
$\cG,\cB$ & inner product in degree one, and $\ip f{Kg}/\rho^2$ in degrees at least two\\
$r_2,r_3,\ v_1,\bar v$ & multipliers of the higher degrees, linear variance of $T$ and bound for $\Var T$\\
$c_j,W_i,M_i$ & scores, their moments over all points, their power sums on a row\\
$\theta,V,g$ & $m/N,\ 2W_2-W_4$, and the loss in Lemma~\ref{lem:caps}\\
$\lambda L,\ \rho S$ & linear part and higher part of $U$\\
\bottomrule
\end{tabular}
\end{center}
\endgroup

\end{document}